\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=25mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The maximum Mostar index of connected graphs},
  pdfauthor={Yunfei Li}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Mo}{\operatorname{Mo}}
\newcommand{\M}{\Mo^{**}}
\newcommand{\irr}{\operatorname{irr}}
\newcommand{\dist}{\operatorname{dist}}

\title{The maximum Mostar index of connected graphs}
\author{Yunfei Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{center}
\small
Xiamen University Tan Kah Kee College, Zhangzhou 363105, Fujian, China
\end{center}
\begin{abstract}
Let $G$ be a connected graph of order $n\ge3$, and let
$a=\lfloor n/3\rfloor$ and $b=n-a$. We prove that the Mostar index
of $G$ is at most $ab(b-1)$, confirming a conjecture of Do\v{s}li\'c
et al. Equality holds if and only if $G\cong K_a\vee\overline{K_b}$
or, for $n\equiv2\pmod3$, $G\cong K_{a+1}\vee\overline{K_{b-1}}$.
For graphs of given order and size, we also maximize the sum of the
irregularity and the number of induced copies of $K_2\cup K_1$ and
characterize all extremal graphs.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{\ensuremath{*}}
\footnotetext[1]{E-mail address: yunfeilitkk@126.com.}
\endgroup

\section{Introduction}

All graphs considered in this paper are simple, undirected and finite.
Let $G=(V,E)$ be a graph. For $v\in V$, let $N_G(v)$ and $d_G(v)$
denote the neighborhood and the degree of $v$, respectively.
We omit the subscript $G$ when no confusion arises.
Let $G_1\vee G_2$ denote the join of $G_1$ and $G_2$.
For two vertices $u,v$ of a connected graph $G$, let
\[
 n_G(u,v)=|\{x\in V(G):\dist_G(x,u)<\dist_G(x,v)\}|.
\]
The Mostar index of $G$, introduced by Do\v{s}li\'c et al.~\cite{Doslic2018},
is defined as
\[
 \Mo(G)=\sum_{uv\in E(G)}|n_G(u,v)-n_G(v,u)|.
\]
It was also studied under the name transmission irregularity
in~\cite{SharafdiniReti2020}. We refer to~\cite{AliDoslic2021} for a survey.

Do\v{s}li\'c et al.~\cite[Conjecture 20]{Doslic2018} conjectured that,
when $3$ divides $n$, the graph $K_{n/3}\vee\overline{K_{2n/3}}$
has the maximum Mostar index among connected graphs of order $n$.
Ali and Do\v{s}li\'c~\cite[Conjecture 6.2]{AliDoslic2021}
stated the conjecture for arbitrary $n$.
Geneson and Tsai~\cite{GenesonTsai2022} obtained an upper bound
of $(5/24+o(1))n^3$ for general graphs.
Miklavi\v{c}, Pardey, Rautenbach and Werner~\cite{MiklavecEtAl2023,MiklavecEtAl2024}
proved the upper bounds $4n^3/27$ for split graphs and
$(2/\sqrt{3}-1)n^3$ for general graphs.
See also~\cite[Section 4.3]{DamnjanovicEtAl2026} for a computational
study of the conjecture. In this paper, we prove the following theorem.

\begin{theorem}\label{thm:main}
Let $G$ be a connected graph of order $n\ge3$,
$a=\lfloor n/3\rfloor$ and $b=n-a$. Then
\[
 \Mo(G)\le ab(b-1).
\]
Equality holds if and only if $G\cong K_a\vee\overline{K_b}$ or
$n\equiv2\pmod3$ and $G\cong K_{a+1}\vee\overline{K_{b-1}}$.
\end{theorem}

To prove Theorem~\ref{thm:main}, we consider the following upper bound
on $\Mo(G)$ due to Pardey, Rautenbach and Werner
(see~\cite[Appendix C.2, pp.~129--130]{Werner2025}).
For a graph $G$ of order $n$, let
\[
 \M(G)=\sum_{uv\in E(G)}
 \bigl(n-2\min\{d(u),d(v)\}+|N(u)\cap N(v)|\bigr).
\]
Let $N_1(G)$ be the number of induced subgraphs isomorphic to
$K_2\cup K_1$. By~\cite[Eq.~(C.1)]{Werner2025},
\[
 \M(G)=\irr(G)+N_1(G),
 \qquad
 \irr(G)=\sum_{uv\in E(G)}|d(u)-d(v)|,
\]
where $\irr(G)$ is the irregularity of $G$~\cite{Albertson1997}.
Abdo, Cohen and Dimitrov~\cite{Abdo} determined the maximum irregularity
of a graph of order $n$. It is also $ab(b-1)$, where $a$ and $b$ are
as in Theorem~\ref{thm:main}. For given order and size, Hansen and
M\'elot~\cite[Theorem 4.4]{HansenMelot2005} showed that the maximum
irregularity is attained by a fanned split graph.

Werner~\cite[p.~129, Lemma 14]{Werner2025} proved that among the graphs
of order $n$ maximizing $\M$ there is one with a universal vertex,
and asked for the maximum value. In Section~2, we determine the maximum
of $\M$ for given order and size. We delete a vertex of minimum degree
and use the resulting identity to prove the bound and characterize
all graphs attaining it. In Section~3, we deduce Theorem~\ref{thm:main}.

\section{The maximum of \texorpdfstring{$\M$}{Mo**} at prescribed order and size}

For an edge $uv$ of a graph of order $n$, put
\[
 z_{uv}=|V(G)\setminus(N[u]\cup N[v])|
       =n-d(u)-d(v)+|N(u)\cap N(v)|,
\]
where $N[u]=N(u)\cup\{u\}$. It follows that
$\sum_{uv\in E(G)}z_{uv}=N_1(G)$ and that
\begin{equation}\label{eq:aux}
 \M(G)=\sum_{uv\in E(G)}(|d(u)-d(v)|+z_{uv}).
\end{equation}
Suppose that $G$ is connected. In $n_G(u,v)-n_G(v,u)$, the contributions
of $u$ and $v$ cancel. The vertices in $N(u)\cup N(v)$ other than
$u$ and $v$ contribute $d(u)-d(v)$ in total. Thus
\[
 |n_G(u,v)-n_G(v,u)|\le |d(u)-d(v)|+z_{uv}.
\]
Summing over all edges, we have
\begin{equation}\label{eq:comparison}
 \Mo(G)\le\M(G).
\end{equation}
Moreover, if $G$ has diameter at most two, each vertex outside $N[u]\cup N[v]$
is at distance two from both $u$ and $v$. Hence (see also~\cite{SharafdiniReti2020,Gao})
\begin{equation}\label{eq:diam}
 \Mo(G)=\irr(G).
\end{equation}

For $n\ge2$ and $0\le k\le n-1$, let
\[
 \mu_{n,k}=\binom{k}{2}+k(n-k),\qquad
 \gamma_{n,k}=k(n-k)(n-k-1).
\]
The graph $K_k\vee\overline{K_{n-k}}$ has $\mu_{n,k}$ edges and
$\M(K_k\vee\overline{K_{n-k}})=\gamma_{n,k}$. Here $K_0$ is the null graph.
Since $\mu_{n,k+1}-\mu_{n,k}=n-k-1$, the $\mu_{n,k}$ are strictly
increasing. Let $\Phi_n$ be the function on $[0,\binom n2]$ obtained
by linear interpolation of the points $(\mu_{n,k},\gamma_{n,k})$.
For $\mu_{n,k}\le x\le\mu_{n,k+1}$,
\begin{equation}\label{eq:phi}
 \Phi_n(x)=\gamma_{n,k}+(x-\mu_{n,k})(n-3k-2).
\end{equation}
In particular, $\Phi_n$ is concave.

A forest is called a \emph{star forest} if each of its components is
a star. We regard an isolated vertex as a star.

\begin{theorem}\label{thm:fixed}
Let $G$ be a graph of order $n\ge2$ and size $m$.
Let $k$ be the largest integer in $\{0,\ldots,n-1\}$ with
$\mu_{n,k}\le m$, and let $r=m-\mu_{n,k}$. Then
\[
 \M(G)\le\Phi_n(m).
\]
Equality holds if and only if $G\cong K_k\vee F$, where $F$ is a
star forest of order $n-k$ and size $r$.
\end{theorem}

Note that $k=\lfloor(2n-1-\sqrt{(2n-1)^2-8m})/2\rfloor$.
If $G$ is complete, then $k=n-1$ and $r=0$. Otherwise,
$0\le r\le n-k-2$. In either case one may take $F$ to be the
union of $K_{1,r}$ and $n-k-r-1$ isolated vertices.
Unlike the fanned split graph in~\cite{HansenMelot2005},
$K_k\vee F$ can have several nontrivial star components after the
$k$ vertices of the clique are deleted.

We first establish a deletion formula. For disjoint vertex sets $X,Y$
of $H$, let $e_H(X,Y)$ count the edges between them, and let $e_H(X)$
count edges of $H[X]$.

\begin{lemma}\label{lem:delete}
Let $v$ be a vertex of minimum degree $s$ in a graph $G$ of order $n$,
$H=G-v$, $p=|E(H)|$, $S=N_G(v)$ and $T=V(H)\setminus S$.
Let $\beta$ count the edges $xy$ of $H$ with $x\in S$, $y\in T$ and
$d_H(x)<d_H(y)$. Then
\[
 \M(G)-\M(H)=p+e_H(S)+s(n-2s)-2\beta.
\]
\end{lemma}

\begin{proof}
Among the edges of $H$, only those joining $S$ and $T$ change
their contributions to $\irr$. For such an edge $xy$ with $x\in S$,
the contribution decreases by one if $d_H(x)<d_H(y)$ and increases
by one otherwise. Thus the total change on $E(H)$ is
$e_H(S,T)-2\beta$. Since $v$ has minimum degree, the new edges
incident with $v$ contribute
\[
 \sum_{x\in S}(d_G(x)-s)
 =2e_H(S)+e_H(S,T)+s-s^2.
\]
An induced $K_2\cup K_1$ containing $v$ either has its edge in $T$,
or has its edge incident with $v$ and its isolated vertex in $T$.
Therefore
\[
 N_1(G)-N_1(H)=e_H(T)+s|T|-e_H(S,T).
\]
Adding the two changes and using
$|T|=n-1-s$ and
$p=e_H(S)+e_H(T)+e_H(S,T)$ gives the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
For $0\le k\le n-1$, define the affine function
\[
 L_{n,k}(x)=(n-3k-2)x+\binom{k+1}{2}(3n-k-2).
\]
By \eqref{eq:phi}, $L_{n,k}$ agrees with $\Phi_n$ on
$[\mu_{n,k},\mu_{n,k+1}]$ for $0\le k\le n-2$. Also,
\begin{equation}\label{eq:line-diff}
 L_{n,k}(x)-L_{n,k-1}(x)=3(\mu_{n,k}-x)
 \quad(1\le k\le n-1).
\end{equation}

It follows that $\Phi_n(x)\le L_{n,k}(x)$ for every $k$, including
$k=n-1$. Indeed, for fixed $x$ the values $L_{n,k}(x)$ are minimized
at the largest $k$ for which $\mu_{n,k}\le x$. At $x=\binom n2$,
the last two lines agree.

We prove the theorem by induction on $n$. The assertion is clear for $n=2$ and
for complete graphs. Assume $n\ge3$ and $m<\binom n2$. Choose $k,r$
as in the theorem, and put $b=n-k$. Thus $0\le r\le b-2$.
Let $v$ be a vertex of minimum degree in $G$ and use the notation
of Lemma~\ref{lem:delete}. Since $k\le n-2$, $L_{n-1,k}$ is defined.
Substituting $m=p+s$, we have
\begin{align*}
 &L_{n,k}(m)-L_{n-1,k}(p)
   -p-\binom{s}{2}-s(n-2s)\\
 &\hspace{35mm}=\frac32(s-k)(s-k-1).
\end{align*}
Using Lemma~\ref{lem:delete} and $\Phi_n(m)=L_{n,k}(m)$, we obtain
\begin{align}
 \Phi_n(m)-\M(G)
 &= L_{n-1,k}(p)-\Phi_{n-1}(p)\notag\\
 &\quad+\Phi_{n-1}(p)-\M(H)\notag\\
 &\quad+\binom{s}{2}-e_H(S)+2\beta\notag\\
 &\quad+\frac32(s-k)(s-k-1).\label{eq:gap}
\end{align}
The first two differences are nonnegative by \eqref{eq:line-diff} and
the induction hypothesis, respectively. Since $e_H(S)\le\binom{s}{2}$
and $s-k$ is an integer, we have $\M(G)\le\Phi_n(m)$.

Suppose now that equality holds. By \eqref{eq:gap},
$\M(H)=\Phi_{n-1}(p)$, $H[S]$ is complete, $\beta=0$ and $s\in\{k,k+1\}$.
Observe that if $S$ contains a nonuniversal vertex of $H$ while
some universal vertex lies outside $S$, the edge between these
two vertices is counted by $\beta$. We distinguish two cases.

\smallskip
\noindent\textit{Case 1. $s=k$.}
Here $p=\mu_{n-1,k}+r$. If $r<b-2$, induction gives
$H=K_k\vee F'$, where $F'$ is a star forest on $b-1$ vertices
with $r$ edges. Since $r<b-2$, no vertex of $F'$ is adjacent to all
other vertices of $F'$. Hence $H$ has exactly $k$ universal vertices. By $\beta=0$ and $|S|=k$, these are precisely the vertices of
$S$. Thus $G-S$ is the disjoint union of $F'$ and the isolated vertex $v$.

If $r=b-2$, then $H$ is complete for $b=2,3$.
For $b\ge4$, we have $p=\mu_{n-1,k+1}$, so induction gives
$H=K_{k+1}\vee\overline{K_{b-2}}$.
In either case $H$ has at least $k+1$ universal vertices.
The condition $\beta=0$ implies that every vertex of $S$ is universal.
Consequently $H-S$ is a star on $b-1$ vertices, with the one-vertex
star allowed. In $G-S$, the vertex $v$ is isolated.
Thus $G=K_k\vee F$ for a star forest $F$ of size $r$.

\smallskip
\noindent\textit{Case 2. $s=k+1$.}
Here $p=\mu_{n-1,k}+r-1$. If $r=0$, then $k\ge1$ (as $p\ge0$).
By \eqref{eq:line-diff},
$L_{n-1,k}(p)>L_{n-1,k-1}(p)\ge\Phi_{n-1}(p)$, contradicting
\eqref{eq:gap}. Hence $r\ge1$, and induction gives $H=K_k\vee F'$
with $F'$ a star forest on $b-1$ vertices having $r-1<b-2$ edges.
As in Case 1, the vertex set $C$ of the clique $K_k$ consists of all universal vertices of $H$. Since $|S|=k+1$ and $\beta=0$, we have $S=C\cup\{x\}$ for
some $x\in V(F')$. If $xy$ is an edge of $F'$, then $y\notin S$
and $d_{F'}(x)\ge d_{F'}(y)$ by $\beta=0$. Thus $x$ is either isolated
in $F'$ or can be chosen as the center of its star component.
Adding $v$ attaches a new leaf to $x$. Again $G=K_k\vee F$ for a
star forest $F$ with $r$ edges.

Conversely, let $G=K_k\vee F$ as in the theorem. The edges within
$K_k$ contribute zero to $\M(G)$. The edges between $K_k$ and $F$
contribute $k[b(b-1)-2r]$ in total by \eqref{eq:aux}. For an edge
of a star of $F$ with $t$ edges, the degree difference is $t-1$
and the number of vertices adjacent to neither endpoint is $b-t-1$.
Each edge of $F$ thus contributes $b-2$ to $\M(G)$. It follows that
\[
 \M(G)=k[b(b-1)-2r]+r(b-2)
       =\gamma_{n,k}+r(n-3k-2)=\Phi_n(m).
\]
This completes the induction.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

Let $a=\lfloor n/3\rfloor$ and $b=n-a$. The slopes of $\Phi_n$
in \eqref{eq:phi} are $n-3k-2$. Thus, when $n\equiv0,1\pmod3$,
the maximum of $\Phi_n$ occurs uniquely at $\mu_{n,a}$.
When $n\equiv2\pmod3$, the maximum is attained throughout the
interval $[\mu_{n,a},\mu_{n,a+1}]$ and nowhere else.
In both cases the maximum is $ab(b-1)$.
At the right endpoint of the constant segment,
$K_{a+1}\vee\overline{K_{b-1}}=K_a\vee K_{1,b-1}$.
Thus Theorem~\ref{thm:fixed} gives the following result.

\begin{corollary}\label{cor:order}
For every graph $G$ of order $n\ge3$,
$\M(G)\le ab(b-1)$. Equality holds if and only if
$G\cong K_a\vee\overline{K_b}$ when $n\equiv0,1\pmod3$, or
$G\cong K_a\vee F$ for a star forest $F$ on $b$ vertices
when $n\equiv2\pmod3$.
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The bound follows from \eqref{eq:comparison} and Corollary~\ref{cor:order}.
Suppose equality holds. Then $\M(G)=ab(b-1)$ and
$G=K_a\vee F$, where $F$ is as in Corollary~\ref{cor:order}.
Since $a\ge1$, the graph has diameter at most two.
By \eqref{eq:diam} and $\M(G)=\irr(G)+N_1(G)$, we must have
$N_1(G)=0$. If $F$ contains an edge and has another component,
the edge together with a vertex of that component induces
$K_2\cup K_1$, a contradiction.
Hence $F$ is edgeless or a spanning star. The latter is possible
only when $n\equiv2\pmod3$, and then
$G=K_{a+1}\vee\overline{K_{b-1}}$.
Conversely, $K_a\vee\overline{K_b}$ has diameter at most two
and Mostar index $ab(b-1)$ by \eqref{eq:diam}.
If $n\equiv2\pmod3$, the second graph has Mostar index
$(a+1)(b-1)(b-2)=ab(b-1)$. This proves the theorem.
\end{proof}

\paragraph{Declaration of competing interest.}
The author declares no competing interests.

\paragraph{Data availability.}
No external data were used in this study.

\paragraph{Declaration of generative AI and AI-assisted technologies.}
The author used ChatGPT (OpenAI) to explore proofs and polish the English.
The author takes full responsibility for the content of this paper.

\end{document}